\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.05in,top=1in,bottom=1in,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{174962}
\usepackage[colorlinks=true,allcolors=ink,pdfdisplaydoctitle=true,
 pdftitle={Exact bilinear complexity of a small integer filter at every output scale},
 pdfauthor={Dylan Souvage},pdfsubject={Bilinear algorithms over the integers}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F_2}

\newcommand{\spn}{\operatorname{span}}
\newcommand{\anc}[1]{\texttt{#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Exact bilinear complexity of a small integer filter\\[4pt]
at every output scale\par}
\vspace{9pt}
{\large Dylan Souvage}\\[3pt]
School of Information, University of California, Berkeley\\[2pt]
\href{mailto:dsouvage@berkeley.edu}{dsouvage@berkeley.edu}
\end{center}

\begin{abstract}
We determine the minimum number of bilinear products needed to filter a $4\times4$ image tile by a $2\times2$ kernel with integer linear maps and a common nonzero integer output scale $s$. The minimum is 21 for odd $s$, 17 for $s$ twice an odd integer, and 16 for $4\mid s$. The same tensor has rank 21 over the binary field. A lattice of rank-one Hankel matrices explains the factor of four. Replacing two grid values by one Gaussian integer evaluation gives the 17-product formula. For the binary lower bound we reduce the exclusion of 20 products to a finite search over subspaces. The classification is formalized in Lean 4 with one native computation. A separate Python checker reproduces the exclusion.
\end{abstract}

\section{What a final division buys}
A direct computation of the nine entries
\[
 Y_{ij}=\sum_{a,b=0}^1 X_{i+a,j+b}K_{ab},\qquad 0\le i,j\le2,
\]
uses 36 products. Several of these products can be shared after changing the linear forms on the inputs. The number that can be saved depends on whether the output map may introduce a denominator.

For a nonzero integer $s$, let $R(s)$ be the least $r$ such that
\begin{equation}\label{eq:model}
 sY=\sum_{t=1}^r U_t(X)V_t(K)\,W_t .
\end{equation}
Here $U_t,V_t$ are integer linear forms and $W_t$ is an integer $3\times3$ array. Only products between the two inputs count. All nine entries use the same scale. Over the integers one can divide each result exactly by $s$ at the end.

\begin{theorem}\label{th:main}
The product counts for this filter are
\[
\begin{array}{c|ccc}
s & \text{odd} & 2\bmod 4 & 0\bmod 4\\ \hline
R(s)&21&17&16 .
\end{array}
\]
The unscaled bilinear rank over $\F$ is also $21$.
\end{theorem}

\noindent
Thus one final binary shift saves four products. A second shift saves one more. RankRing lists 21, 18 and 16 products at scales 1, 2 and 4~\cite{rr}. The author previously posted the improvement to 17 at scale two~\cite{post}. Our bounds allow unbounded integer coefficients and concern product counts alone.

\newpage
\section{The obstruction at sixteen products}
View an array $h$ indexed by $\{0,1,2,3\}^2$ as the $4\times9$ matrix
\[
 H(h)_{(a,b),(i,j)}=h_{a+i,b+j}.
\]
Write $\mathcal H$ for the image of this map over the field in use. For a pixel $p$ let $E_p=H(e_p)$, where $e_p$ is the corresponding coordinate array. The sixteen matrices $E_p$ have nonempty disjoint supports. In particular $\dim\mathcal H=16$ over every field.

Write $u_{tp},v_{t,ab},w_{t,ij}$ for the entries of $U_t,V_t,W_t$. Comparing coefficients in~\eqref{eq:model} gives
\begin{equation}\label{eq:slices}
 sE_p=\sum_t u_{tp} M_t,\qquad
 (M_t)_{(a,b),(i,j)}=v_{t,ab}w_{t,ij}.
\end{equation}
Over $\Q$ the $M_t$ must span a space containing $\mathcal H$. Thus $r\ge16$. At equality the $M_t$ form a basis of $\mathcal H$ and each is an integral rank-one matrix in that space. We now identify a restriction on all such matrices.

\begin{lemma}\label{lem:mixed}
If $H(h)$ is integral and has rank at most one over $\Q$, then
\[
 4\mid\Delta(h),\qquad
 \Delta(h)=h_{11}-h_{21}-h_{12}+h_{22}.
\]
\end{lemma}

\begin{proof}
The zero case is immediate. For a nonzero matrix divide a nonzero column by the gcd of its entries to get a primitive integer column $v$. Every column is a rational multiple of $v$. Applying an integer linear functional taking $v$ to $1$ shows that each multiplier is integral. Thus $H(h)=vw^{\mathsf T}$ over $\Z$.

Some entry of $v$ is odd. Reflect either index as needed to put an odd entry at $(0,0)$. A reflection reverses the corresponding kernel and output indices together and only changes the sign of $\Delta$. Write $a,b,c,d$ for the entries of $v$ at $(0,0),(1,0),(0,1),(1,1)$ and put $z=w_{11}$. Then $\Delta=(a-b-c+d)z$.

Entries with the same index sum agree, giving
\[
 az=bw_{01},\qquad aw_{01}=cw_{00},\qquad
 dz=bw_{12},\qquad aw_{12}=cz.
\]
Hence $adz=bcz$ and $a^2z=bcw_{00}$. Substitution gives
\[
 a^3\Delta=(a-b)(a-c)a^2z=b(a-b)c(a-c)w_{00}.
\]
Both $b(a-b)$ and $c(a-c)$ are even. Since $a$ is odd, the result follows. No division by $z$ or any possibly zero entry was used.
\end{proof}

In~\eqref{eq:slices} at length 16, apply the lemma to each summand and take $p=(1,1)$. Since $\Delta(e_p)=1$, we obtain $4\mid s$.

\newpage
\section{The integral lattice and the scale-four formula}

For $h\in\Z^{4\times4}$ the condition in Lemma~\ref{lem:mixed} is part of an exact lattice description. Let $\Lambda$ be the integer span of arrays $h$ for which $H(h)$ has rank one. Introduce a change of coordinates on each axis,
\[
 T(q_0,q_1,q_2,q_3)=(q_0,q_3,q_1,q_1-q_2).
\]
The inverse has integer entries. Set $D=\operatorname{diag}(1,1,1,2)$.

\begin{proposition}\label{prop:lattice}
The lattice satisfies
\[
 (T\otimes T)\Lambda=(D\otimes D)\Z^{16}.
\]
In particular $\Z^{16}/\Lambda\simeq(\Z/2\Z)^6\oplus\Z/4\Z$.
\end{proposition}
\begin{proof}
Fix either coordinate of $h$ and denote the four entries along the other axis by $q_0,\ldots,q_3$. The two-row Hankel matrix with rows $(q_0,q_1,q_2)$ and $(q_1,q_2,q_3)$ is a submatrix of $H(h)$, since every fixed index can be split as a kernel index plus an output index. Its minors give $q_1^2=q_0q_2$ and $q_2^2=q_1q_3$. Thus $q_1$ and $q_2$ have the same parity.

In the transformed array, entries in the last row or column are therefore even. Their intersection is $\Delta(h)$, a multiple of four. This proves inclusion in the displayed lattice.

For the converse take $G=\{0,\infty,1,-1\}$ and set $e(t)=(1,t,t^2,t^3)$ for finite $t$, with $e(\infty)=(0,0,0,1)$. Each $e(t)$ has a rank-one Hankel matrix. The vectors $Te(t)$ generate $D\Z^4$. Indeed $0,\infty$ give the first two unit vectors, and clearing these coordinates in the two remaining vectors leaves tails $(1,0)$ and $(-1,-2)$. The sixteen products $e(t)\otimes e(u)$ have rank-one matrices and generate the required lattice. The quotient follows by counting the diagonal entries of $D\otimes D$.
\end{proof}

\paragraph{Construction.}
The last proof also gives the length-16 formula. The lattice contains $4e_p$ for every pixel $p$, so write each $4e_p$ in that same basis of sixteen product vectors. Apply $H$ and use the expansion coefficients as $u_{tp}$ in~\eqref{eq:slices}. This realizes $4Y$ over the integers. Scaling one linear map realizes every nonzero multiple of four.

For an explicit expansion, the one-dimensional identity is
\begin{align*}
2q={}&2(q_0-q_2)e(0)+2(q_3-q_1)e(\infty)\\
     &+(q_2+q_1)e(1)+(q_2-q_1)e(-1).
\end{align*}
Using this identity on both axes gives the required coefficients of $4e_p$. The lattice has index $256$, and the least positive integer carrying the whole ambient lattice into it is $4$.

\newpage
\section{Seventeen products at scale two}

To see how one extra product halves the required scale, interchange the pixel and output slots in~\eqref{eq:slices}. The resulting map multiplies $K(x,y)$ of bidegree at most $(1,1)$ by $B(x,y)$ of bidegree at most $(2,2)$. Coefficients of $C=KB$ are indexed by the pixels. The coefficient of $K_{ab}B_{ij}$ in $C_p$ is exactly $[p=(a+i,b+j)]$. Any decomposition of $2C$ therefore gives one of $2Y$ by interchanging the two slots back.

\paragraph{Two missing grid values.}
For cubics, the interpolation polynomials at $0,\infty,+1,-1$ are
\[
 L_0=1-x^2,\quad L_\infty=x^3-x,\quad
 L_+=(x^2+x)/2,\quad L_-=(x^2-x)/2 .
\]
Evaluation at infinity takes the coefficient at the allowed top degree, so it respects products with the stated degree bounds. Write $L_{tu}=L_t(x)L_u(y)$ and $c_{tu}=C(t,u)$. Omit $(+,+)$ and $(+,-)$ from $G^2$, retaining 14 scalar products. At $(\mathrm i,-\mathrm i)$ the four weights $L_{++},L_{+-},L_{-+},L_{--}$ are respectively
\[
 1/2,\qquad -\mathrm i/2,\qquad \mathrm i/2,\qquad 1/2 .
\]
Let $A$ be the sum of the twelve interpolation terms with at least one index in $\{0,\infty\}$. Put $z=C(\mathrm i,-\mathrm i)-A(\mathrm i,-\mathrm i)$. The missing values satisfy $c_{++}=2\Re z-c_{--}$ and $c_{+-}=c_{-+}-2\Im z$. Hence
\begin{align*}
 2C={}&2A+2(L_{--}-L_{++})c_{--}+2(L_{-+}+L_{+-})c_{-+}\\
      &+4L_{++}\Re z-4L_{+-}\Im z .
\end{align*}

\paragraph{Integrality and cost.}
The polynomials $2L_{tu}$ in $2A$ are integral. Moreover $L_0$ and $L_\infty$ evaluated at either imaginary unit are even Gaussian integers, so $A(\mathrm i,-\mathrm i)$ uses Gaussian integer weights. Each $4L_{\pm\pm}$ is integral. The other two coefficients simplify to
\[
 2(L_{--}-L_{++})=-x^2y-xy^2,\qquad
 2(L_{-+}+L_{+-})=x^2y^2-xy .
\]

Writing the two complex inputs as $a+b\mathrm i$ and $c+d\mathrm i$, compute $ac$, $bd$ and $(a+b)(c+d)$. Their integer combinations give both coordinates of the product. Thus $14+3=17$ products suffice. Lemma~\ref{lem:mixed} excludes sixteen at every scale $s\equiv2\pmod4$, and multiplying this construction by $s/2$ proves equality.

\newpage
\section{A division-free formula and the binary reduction}
RankRing supplied a 21-product formula for $Y$~\cite{rr}. We include a change of basis of that construction so that both the unscaled upper bound and its reduction modulo two can be checked directly.

\begin{center}
\small
\begin{tabular}{r@{\quad}l@{\quad}l@{\quad}l}
\toprule
$t$ & $U_t$ (tile) & $V_t$ (kernel) & $W_t$ (output)\\
\midrule
1 & \texttt{..a...1a...1....} & \texttt{a1..} & \texttt{.a1......} \\
2 & \texttt{....1a..1.a..1a.} & \texttt{..a1} & \texttt{.......a.} \\
3 & \texttt{....1.b11..a....} & \texttt{1..a} & \texttt{..a......} \\
4 & \texttt{.........a1.....} & \texttt{.11.} & \texttt{1.aaa..11} \\
5 & \texttt{.....1a..1......} & \texttt{11aa} & \texttt{111aaa111} \\
6 & \texttt{..11.b.1.b1b....} & \texttt{.a..} & \texttt{..a......} \\
7 & \texttt{....a1..a.1.....} & \texttt{1.aa} & \texttt{...1..a.1} \\[3pt]
8 & \texttt{....1b1.1a......} & \texttt{1..a} & \texttt{..11....1} \\
9 & \texttt{.....b1..a......} & \texttt{1.aa} & \texttt{11.aaa...} \\
10 & \texttt{.....1....1.....} & \texttt{.111} & \texttt{..1111...} \\
11 & \texttt{.b....1a.a21....} & \texttt{.1..} & \texttt{.1...a...} \\
12 & \texttt{.....a1.........} & \texttt{aa.1} & \texttt{.111.aaa.} \\
13 & \texttt{.....a1...a1....} & \texttt{.1.1} & \texttt{..1..1..1} \\
14 & \texttt{....a1...a1.....} & \texttt{1.a.} & \texttt{1..a..1..} \\[3pt]
15 & \texttt{....1b1.1b....a.} & \texttt{..a.} & \texttt{.......11} \\
16 & \texttt{1...1....1a.....} & \texttt{a...} & \texttt{a........} \\
17 & \texttt{.1...a1...a.....} & \texttt{.1..} & \texttt{12...b...} \\
18 & \texttt{.....a1.a...a...} & \texttt{..a.} & \texttt{......1..} \\
19 & \texttt{.....a1...b1...a} & \texttt{...a} & \texttt{........1} \\
20 & \texttt{.aa....a...1....} & \texttt{a...} & \texttt{.1.......} \\
21 & \texttt{....1a..11a..1..} & \texttt{...a} & \texttt{......aa.} \\
\bottomrule
\end{tabular}
\end{center}
\noindent
Read each string in row-major order. The symbols \texttt{b}, \texttt{a}, \texttt{.}, \texttt{1}, \texttt{2} denote $-2,-1,0,1,2$ respectively. For example the first row contributes
\[
 (-X_{02}+X_{12}-X_{13}+X_{23})(-K_{00}+K_{01})
\]
with coefficient $-1$ at output $(0,1)$ and $+1$ at $(0,2)$. Summing the products of the three coefficient entries down the table gives $1$ if $p=(a+i,b+j)$ and $0$ otherwise. The ancillary files verify all $16\cdot4\cdot9=576$ identities.

The table uses 189 nonzero coefficients. We obtained it by replacing basis elements in the span of the kernel-output matrices, recomputing the tile factors and making two-term basis changes. We claim no sparsity optimum.

Scaling the table gives $R(s)\le21$ for all $s$. Reduction modulo two gives the binary upper bound. Conversely any integer formula at odd scale reduces to a binary formula of the same or shorter length. It remains to exclude length 20 over $\F$.

\newpage
\section{Reducing the binary problem to four dimensions}

Work over $\F$. If twenty products suffice, their kernel-output matrices span a subspace containing $\mathcal H$ by~\eqref{eq:slices}. We may enlarge this span to a space $W$ of dimension exactly 20 by adjoining rank-one coordinate matrices outside it, one at a time. Then $W$ is generated by rank-one matrices, contains $\mathcal H$, and $D'=W/\mathcal H$ is four-dimensional in a quotient of dimension $36-16=20$.

\paragraph{A nine-dimensional subspace.}
In one dimension the slice space consists of matrices
\[
 \begin{pmatrix}a&b&c\\ b&c&d\end{pmatrix}.
\]
Replace the columns $c_0,c_1,c_2$ by $c_0+c_1,c_1+c_2,c_1$. This is invertible. Put $u_0=(1,0)$, $u_1=(0,1)$ and $u_2=(1,1)$, with subscripts cyclic. At new column $i$ express its vector in the basis $(u_i,u_{i+1})$. The second coordinate is $b+c$ in all three columns. The three first coordinates are free by dimension.

The space $\mathcal H$ is the tensor product of two such slice spaces, by factoring its coordinate masks. Make the column change on both axes. In cell $(i,j)$ use the local basis
\[
 u_i\otimes u_j,\quad u_{i+1}\otimes u_j,\quad
 u_i\otimes u_{j+1},\quad u_{i+1}\otimes u_{j+1}.
\]
The coordinates in $\mathcal H$ have the form $(a_{ij},b_j,c_i,d)$ with all sixteen bits independent. Let $Z$ be the nine-dimensional subspace supported on first coordinates. The column changes preserve rank. The cell-dependent bases serve only to encode vectors after those changes.

\paragraph{Labels.}
In the resulting 27-dimensional space modulo $Z$, the image of $\mathcal H$ has seven basis masks, one for each $b_j,c_i,d$. They have disjoint support. Clear one fixed pivot in each mask to obtain a linear label map $\lambda$ with kernel $\mathcal H/Z$.

For each label $q$, let $A_q$ span all projections modulo $Z$ of rank-one matrices carrying that label. To list these, choose any nonzero four-bit kernel vector and any nonzero nine-bit output mask. At every selected cell express that same vector in the local basis and discard its first bit. This enumerates all $15\cdot511$ possibilities. Direct computation gives $A_0=0$ and the following nonzero dimensions.
\[
\begin{array}{c|rrr}
 \dim A_q&1&2&3\\ \hline
 \text{number of labels}&5\,190&45&6
\end{array}
\]
A candidate $D'$ must satisfy $\dim\sum_{q\in D'}A_q=11$, since the projected generators span $W/Z$ and $\dim W-\dim Z=11$.

\newpage
\section{Excluding every candidate}
Here is the full search used in \anc{short.py}. For a set of labels $S$ write $A(S)=\sum_{q\in S}A_q$. The gain of a set $T$ over $S$ is
\[
 g_S(T)=\dim(A(S)+A(T))-\dim A(S).
\]
These gains are subadditive in $T$ and can only decrease as $S$ grows.

\paragraph{Root and plane.}
Order the 5,241 occupied labels by decreasing dimension, breaking ties by increasing integer label. Try each as the first occupied label $p$ of $D'$. At this step discard earlier labels. None can belong to a candidate whose first occupied label is $p$.

Apart from $0,p$, the points of $D'$ form seven pairs $\{x,x+p\}$. Some pair must gain at least two over $\{p\}$, since otherwise the total dimension is at most $3+7=10$. Call such a pair strong. To list all strong pairs try both occupied endpoints together and also every single occupied endpoint of dimension at least two, allowing its mate to be empty. Compute actual gains and keep ties.

For each strong pair $\{t,t+p\}$ take $P=\spn(p,t)$ and $r=\dim A(P)$. The search checks $r\in\{3,4,5\}$ in every case. If $P\subset D'$, the three nonzero cosets in $D'/P$ are $X,Y,X+Y$. Set $k=3$ for $r=3$, and $k=2$ otherwise.

\paragraph{Which cosets to keep.}
Retain every nonzero coset $X$ of $P$ with $g_P(X)\ge k$. A coset consists of two pairs. Gain at least three requires a strong pair by subadditivity. Gain two without a strong pair requires both pairs to have an occupied endpoint. Two such endpoints differ by $t$ or $t+p$. This gives a complete list of candidates for exact gain tests.

Write $M$ for the maximum of $k-1$ and all retained gains. For each plane the checker verifies
\begin{equation}\label{eq:budget}
 r+M+2(k-1)<11.
\end{equation}
With at most one retained coset the three separate gains would sum to at most $M+2(k-1)$, too little by~\eqref{eq:budget}. For every pair of distinct retained cosets $X,Y$, look up $g_P(X+Y)$, using the upper bound $k-1$ if absent. If $r$ plus the two gains and this bound reaches eleven, compute the actual dimension on $P\cup X\cup Y\cup(X+Y)$. This last step includes every occupied label in the third coset even when it was below threshold.

Coset addition is computed by adding the representatives in $\F$ and reducing modulo $P$. The minimum integer representative is obtained by clearing leading pivots in descending order, so adding already reduced representatives also works.

\newpage
\section{Finite result and verification}
The table records the run of \anc{short.py} without symmetry reduction. The columns count search paths. A given four-space may occur along several paths. The final column counts full dimension tests, including cases where the third coset has the greatest gain.
\begin{center}
\begin{tabular}{crrr}
\toprule
$r$ & Root and plane choices & Retained cosets & Joint tests\\
\midrule
3 & 18,126 & 15,972 & 25,263\\
4 & 1,716 & 96,900 & 33,115\\
5 & 339 & 22,473 & 52,572\\
\midrule
Total & 20,181 & 135,345 & 110,950\\
\bottomrule
\end{tabular}
\end{center}
Every joint dimension is at most ten. A hypothetical four-space attaining eleven would occur at its first occupied root, at some strong pair through that root and at a pair of retained cosets by~\eqref{eq:budget}. Its sum of separate gains could not fall below the joint gain. It would therefore survive to a joint test, a contradiction. This proves the binary lower bound and completes Theorem~\ref{th:main}.

\paragraph{Lean statements.}
In \anc{Shift17.lean}, \anc{ShiftBound.Formula} expresses~\eqref{eq:slices} for all indices. The three factors are arbitrary integer arrays. In \anc{TileBinary.lean}, \anc{Tile.Binary} gives the same model over \anc{ZMod 2} at scale one. The final theorems \anc{ShiftBound.allScales} and \anc{ShiftBound.binary\_optimum} in \anc{FilterScales.lean} assert the respective least lengths.

The formal checker works directly with 36-bit matrices. It verifies coverage of the rank-one generators and uses upper bounds on generator counts to exclude every extension. The soundness theorem \anc{Tile.complete}, the three formulas and the even-scale classification use only standard Lean axioms. The closed Boolean check \anc{Tile.finished} uses \anc{native\_decide} once. Thus the binary and odd-scale conclusions also trust the Lean compiler and runtime. The lattice description in Proposition~\ref{prop:lattice} and the derivation of the interpolation weights are written arguments outside Lean.

\paragraph{Reproduction.}
From \anc{anc/}, with Python 3.10 or newer, run
\begin{verbatim}
python3 -I -B check.py
python3 -I -B short.py
python3 -I -B replay.py /path/to/built/mathlib
\end{verbatim}
The first checks all three arrays and their Lean encodings. The second reconstructs the finite search without a transcript. The third requires Lean 4.36.0 and a built \href{https://github.com/leanprover-community/mathlib4/tree/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{mathlib checkout at \anc{fc4f59e577fe}}. It builds sixteen modules in a fresh directory and checks the reported axiom dependencies.

\newpage
\section{Relation to earlier work}
The rational count of sixteen accords with the nested minimal filtering construction described by Lavin and Gray~\cite{lg}. Ju and Solomonik~\cite{js} develop a general framework for bilinear convolution algorithms and their costs. Meng and Brothers~\cite{mb} already use complex evaluation, conjugation and three-product complex arithmetic in Winograd filtering. The feature needed here is the choice of two omitted grid values that makes the entire reconstruction integral after doubling.

For finite fields we use the rank-one covering formulation described by Covanov~\cite{cov}. Wang~\cite{wang} gives a general framework for lower bounds, with applications including univariate polynomial multiplication. Our finite computation exploits the nine independent cell coordinates of the present bivariate problem.

The division-free formula in Section 5 builds on RankRing's public construction~\cite{rr}. The binary exclusion proves that the corresponding open target of twenty products cannot be reached in model~\eqref{eq:model}. The scale-two improvement~\cite{post} trades one product for a denser formula. The supplied arrays have 180 nonzero entries, compared with 148 for the earlier 18-product example. No hardware speedup is asserted.

\paragraph{Methodology.}
Dylan Souvage directed the project. OpenAI Codex developed the arguments, wrote the formalization, verification programs and manuscript, and checked sources. Kiro Crew assisted with coefficient reductions. GPT-5.6 Luna in Kiro Crew challenged the handling of ties and omitted cosets. The final Python test uses a direct upper bound for the third gain. Google Gemini was consulted on divisibility, degenerate factors, interpolation and symmetries. No independent human mathematical review is claimed.

\end{document}